\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[margin=1in]{geometry}
\usepackage{enumitem}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\cH}{\mathcal H}
\newcommand{\cK}{\mathcal K}

\newcommand{\cE}{\mathcal E}
\newcommand{\J}{\mathbb J}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\title{The Exact Long-Sampling Infimum for a Circular Observer in the Minkowski Vacuum}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\texttt{teller.lin@outlook.com}\\ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{16 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For the massless minimally coupled real Klein--Gordon field on four-dimensional Minkowski spacetime, we determine the long-sampling infimum of the energy density measured by a uniformly rotating observer, relative to the global Minkowski vacuum, when the infimum is taken over all global Hadamard states. The answer is a four-channel spectral trace-norm functional built from the positive and negative helical-frequency Gram matrices of the tetrad derivatives. The lower bound follows from global Hadamard microlocal spectral control, a frequency-box estimate for the wrong-way spectral measure, windowed CCR positivity, and an approximate-identity/Fatou argument. The matching upper bound is realized as an infimizing sequence of genuinely global, helically invariant, quasifree Hadamard states. Each approximant is obtained from a measurable finite-rank symplectic compression and the exact ground covariance of a positive regulated quadratic Hamiltonian. No light-cylinder boundary, global helical ground state, finite total Minkowski energy, or Minkowski-Fock implementability is assumed. We do not claim that the known scalar QEI constant is saturated, nor that a minimizing Hadamard state exists.
\end{abstract}
\noindent\textbf{Keywords.} circular motion, Hadamard states, quantum energy inequalities, quasifree states.

\section{Problem and statement}
Work in four-dimensional Minkowski spacetime with signature $(+---)$ and units $c=\hbar=1$. Let $\Phi$ be a real massless minimally coupled Klein--Gordon field. Fix $R>0$ and $\Omega>0$ with $v=R\Omega\in(0,1)$, and put $\Gamma=(1-v^2)^{-1/2}$. The observer follows
\begin{equation}
 \gamma(s)=(t,r,\phi,z)=(\Gamma s,R,\Gamma\Omega s,0),
\end{equation}
where $s$ is proper time. Along the orbit use the orthonormal tetrad
\begin{align}
 e_0&=\Gamma(\partial_t+\Omega\partial_\phi),& e_1&=\partial_r,\\
 e_2&=\Gamma(v\partial_t+r^{-1}\partial_\phi),& e_3&=\partial_z.
\end{align}
All tetrad fields are evaluated at $r=R$ when acting on the orbit. The measured energy density is
\begin{equation}
 \cE(s)=\frac12\sum_{A=0}^3 (e_A\Phi)^2(\gamma(s)).
\end{equation}
Let $g\in C_0^\infty(\R,\R)$ satisfy $\|g\|_2=1$, and set $g_T(s)=T^{-1/2}g(s/T)$. For a global Hadamard state $\omega$, write the vacuum-subtracted sampled energy as
\begin{equation}
 \mathcal Q_T(\omega)=\int_\R ds\,g_T(s)^2\big(\langle\cE(s)\rangle_\omega-\langle\cE(s)\rangle_0\big),\qquad
 E_T=\inf_{\omega\in\mathfrak H_{\rm glob,H}}\mathcal Q_T(\omega),
\end{equation}
where $0$ denotes the global Minkowski vacuum and $\mathfrak H_{\rm glob,H}$ is the class of all global Hadamard states. States in the infimum may depend on $T$ and need not be stationary or quasifree.

Use the positive Minkowski-frequency cylindrical modes
\begin{equation}
 u_{mpk}(x)=J_m(pr)e^{im\phi+ikz-iEt},\qquad E=(p^2+k^2)^{1/2},\quad p>0,\ k\in\R,\ m\in\Z,
\end{equation}
with measure $p\,dp\,dk/(8\pi^2E)$. Define $\lambda=\Gamma|E-m\Omega|$. On the two admissible branches set
\begin{equation}
 E_\pm=m\Omega\pm\lambda/\Gamma,\qquad p_\pm=(E_\pm^2-k^2)^{1/2},\qquad E_\pm>|k|.
\end{equation}
The four tetrad-derivative coefficient vector at the orbit is
\begin{equation}
 V_{mpk}=\begin{pmatrix}
 -i\Gamma(E-m\Omega)J_m(pR)\\ pJ_m'(pR)\\ i\Gamma(m/R-vE)J_m(pR)\\ ikJ_m(pR)
 \end{pmatrix}.
\end{equation}
The absolute Jacobian is $p\,dp/E=d\lambda/\Gamma$ on either fixed-sign branch. With the negative-helical-frequency creation coefficient conjugated, define the positive semidefinite $4\times4$ Gram matrices
\begin{equation}
 \begin{aligned}
 G_+(\lambda)&=\sum_m\int_{E_+>|k|}\frac{dk}{8\pi^2\Gamma}\,V_+V_+^*,\\
 G_-(\lambda)&=\sum_m\int_{E_->|k|}\frac{dk}{8\pi^2\Gamma}\,\overline{V_-}V_-^T,\\
 C(\lambda)&=G_+(\lambda)-G_-(\lambda).
 \end{aligned}
 \label{eq:grams}
\end{equation}
Here $V_\pm$ means $V_{m,p_\pm,k}$ with $E=E_\pm$. The negative-branch transpose/conjugation in (\ref{eq:grams}) is part of the definition and is not interchangeable with $V_-V_-^*$.

\begin{theorem}[Exact circular-orbit long-sampling infimum]
The global Hadamard pullback and spectral estimates proved in Lemmas~\ref{lem:wrongway}--\ref{lem:window} imply
\begin{equation}
 \boxed{\lim_{T\to\infty}E_T=I_{\rm circ}:=
 \frac12\int_0^\infty\!\left[\tr|G_+(\lambda)-G_-(\lambda)|-\tr(G_+(\lambda)+G_-(\lambda))\right]d\lambda.}
 \label{eq:main}
\end{equation}
Equivalently, writing $C_-:=(-C)_+$,
\begin{equation}
 I_{\rm circ}=\int_0^\infty\left[\tr C_-(\lambda)-\tr G_-(\lambda)\right]d\lambda.
\end{equation}
The infimum is not asserted to be attained by a single global Hadamard state. The theorem does not assert equality with, or saturation of, the published scalar QEI constant.
\end{theorem}

\section{Mode normalization and geometric checks}
The cylindrical expansion follows from
\begin{equation}
 \frac{d^3\mathbf p}{(2\pi)^3 2E}
 =\frac{p\,dp\,dk}{8\pi^2E}\sum_{m\in\Z}
\end{equation}
after the azimuthal Fourier integral. The angular factor $2\pi$ has already been included. Along $\gamma$, $u_{mpk}(\gamma(s))=J_m(pR)e^{-i\Gamma(E-m\Omega)s}$. Differentiating with the orthonormal tetrad gives the displayed $V_{mpk}$. Since $p\,dp=E\,dE$, the branch measure is exactly $dk\,d\lambda/(8\pi^2\Gamma)$, with no residual $E^{-1}$ and no extra factor of two.

The two helical signs occur among positive Minkowski-energy modes. For fixed $\lambda>0$, choose $m$ large enough that $m\Omega>\lambda/\Gamma$, and then choose $k$ in a compact interval with $|k|<m\Omega-\lambda/\Gamma$. Both $E_+$ and $E_-$ are positive and exceed $|k|$. Thus the pairing used below does not invoke negative Minkowski energy. The negative helical sector is exponentially suppressed at large angular momentum at fixed subluminal orbit radius, but it is not empty.

\section{The global Hadamard wrong-way spectral estimate}
Let $D_A(s)=e_A\Phi(\gamma(s))$ and let $W_{AB}(s,s')$ be the differentiated Minkowski-vacuum two-point distribution. The helical isometry transports the tetrad, so $W_{AB}(s,s')=W_{AB}(s-s')$. Its trace is a positive-type tempered distribution. By the Bochner--Schwartz theorem its Fourier transform is a positive tempered measure. With the Fourier convention $\widehat f(\nu)=\int e^{i\nu s}f(s)ds$, the negative-frequency part of this measure is the transpose of $G_-(|\nu|)$.

\begin{lemma}[Wrong-way spectral $L^1$ bound]\label{lem:wrongway}
Let $\mu$ be the positive scalar measure obtained by taking the trace of the matrix-valued spectral measure of $W$. Then
\begin{equation}
 \mu((\{-\lambda:\lambda>0\}))=\int_0^\infty\tr G_-(\lambda)\,d\lambda<\infty.
 \label{eq:wrongway}
\end{equation}
Moreover, $\mu(\{0\})=0$.
\end{lemma}
\begin{proof}
Choose $\chi\in C_0^\infty(\R)$ with $\int\chi\ne0$, and put $q=\chi*\widetilde\chi$, where $\widetilde\chi(s)=\overline{\chi(-s)}$. Then $q$ is compactly supported and of positive type, and $\widehat q=|\widehat\chi|^2$. In particular, there are $\delta,c>0$ such that $\widehat q(\xi)\ge c$ for $|\xi|\le\delta$. The product $qW$ is of positive type (Schur product theorem), and its Fourier transform is the convolution $\widehat q*\mu$.

The pullback of the global Hadamard wavefront set to a timelike curve has only the future-frequency wavefront direction. Multiplication by $q$ localizes the difference variable without changing this one-sided exclusion. Hence $\widehat{qW}(\xi)=(\widehat q*\mu)(\xi)$ is rapidly decreasing as $\xi\to-\infty$. Choose $r=\delta/2$ and centers $-jr$ for integers $j\ge1$. Positivity and the lower bound on $\widehat q$ give the frequency-box estimate
\begin{equation}
 c\,\mu([-jr-r,-jr+r])
 \le (\widehat q*\mu)(-jr)
 \le C_N(1+jr)^{-N}
 \label{eq:box}
\end{equation}
for every $N$. These boxes cover $(-\infty,-r]$ with bounded overlap. Summing (\ref{eq:box}) with $N>1$ proves finite wrong-way mass. The remaining compact interval has finite measure because $\mu$ is locally finite.

There is no atom at zero. In the cylindrical representation, for each fixed $m$ the equation $E=m\Omega$ is a measure-zero level set in $(p,k)$ for the measure $p\,dp\,dk/E$; for $m=0$ it reduces to the origin, where the derivative coefficients vanish as well. A countable sum of these zero atomic masses is zero. This proves (\ref{eq:wrongway}).
\end{proof}

\begin{lemma}[Schwartz leakage and approximate identity]\label{lem:window}
Let $K_T(\xi)=T|\widehat g(T\xi)|^2/(2\pi)$. Then $K_T$ is an even nonnegative approximate identity of total mass one. If $\mu_+$ is the positive-frequency part of the reference spectral measure, has polynomial growth, and has no atom at zero, then
\begin{equation}
 \lim_{T\to\infty}\int_{(0,\infty)}d\mu_+(\omega)
 \int_0^\infty K_T(\alpha+\omega)\,d\alpha=0.
 \label{eq:leak}
\end{equation}
For the wrong-way part $\mu_-$, which is finite by Lemma~\ref{lem:wrongway},
\begin{equation}
 \lim_{T\to\infty}\int_{(0,\infty)}d\mu_-(\omega)
 \int_0^\infty K_T(\alpha-\omega)\,d\alpha=\mu_-((0,\infty)).
 \label{eq:wrongdesired}
\end{equation}
The windowed commutator matrix converges to $C(\alpha)$ at almost every positive Lebesgue point of its locally integrable density.
\end{lemma}
\begin{proof}
For each fixed $\omega>0$, the inner integral in (\ref{eq:leak}) equals a Schwartz tail beginning at $T\omega$ and tends to zero. To control the integral uniformly, fix $\varepsilon>0$ and choose $\delta>0$ so that $\mu_+((0,\delta))<\varepsilon$, using local finiteness and the absence of a zero atom. The contribution from $(0,\delta)$ is at most $\varepsilon$. On $[\delta,\infty)$, for every $N$ the Schwartz bound gives $\int_0^\infty K_T(\alpha+\omega)d\alpha\le C_N(1+T\omega)^{-N}$. Polynomial growth of $\mu_+$ and a choice of $N$ larger than its growth order make the remaining integral tend to zero. This proves (\ref{eq:leak}).

For (\ref{eq:wrongdesired}), the inner integral is bounded by one and tends to one for every $\omega>0$; dominated convergence applies because $\mu_-$ is finite. Finally, $K_T*C\to C$ at almost every Lebesgue point of the locally integrable matrix density. The reflected contribution from the opposite half-line is controlled by the same no-atom/Schwartz-tail argument.\end{proof}

\section{Windowed CCR lower bound and normalization}
For $\alpha>0$, define the smeared observables
\begin{equation}
 X_{A,T}(\alpha)=\int_\R ds\,g_T(s)e^{i\alpha s}D_A(s),
\end{equation}
understood as operator-valued distributions smeared with the displayed test function. Define the normalized Gram matrices
\begin{align}
 (A_T)_{AB}(\alpha)&=\frac{1}{2\pi}\,\omega\!\left(X_{A,T}(\alpha)X_{B,T}(\alpha)^\dagger\right),\\
 (B_T)_{AB}(\alpha)&=\frac{1}{2\pi}\,\omega\!\left(X_{B,T}(\alpha)^\dagger X_{A,T}(\alpha)\right).
\end{align}
For every coefficient vector, these are positive semidefinite Gram matrices. Their difference is the state-independent windowed commutator matrix
\begin{equation}
 A_T(\alpha)\ge0,\quad B_T(\alpha)\ge0,\quad A_T(\alpha)-B_T(\alpha)=C_T(\alpha).
\end{equation}
For any Hermitian $C=A-B$ with $A,B\ge0$,
\begin{equation}
 \tr B\ge\tr C_-.
 \label{eq:traceineq}
\end{equation}
Indeed, $\tr C_-=\max_{0\le P\le I}-\tr(PC)$, and $-\tr(PC)=\tr(PB)-\tr(PA)\le\tr B$.

The normalization can be seen directly. For each real $D_A$, Parseval gives
\begin{equation}
 \int_\R ds\,g_T(s)^2\,\Delta\langle D_A(s)^2\rangle
 =\int_\R\frac{d\alpha}{2\pi}\,
 \Delta\omega\!\left(X_{A,T}(\alpha)^\dagger X_{A,T}(\alpha)\right),
\end{equation}
where $\Delta\omega=\omega-\omega_0$. The negative-$\alpha$ integrand equals the positive-$\alpha$ integrand because the state-independent commutator cancels in the difference and $X_{A,T}(-\alpha)=X_{A,T}(\alpha)^\dagger$. Thus the full-frequency integral is twice the positive-half-axis integral. The physical factor $1/2$ in $\cE=\frac12\sum_A D_A^2$ cancels this doubling, giving exactly
\begin{equation}
 \mathcal Q_T(\omega)=\int_0^\infty d\alpha\,\tr\big(B_T(\alpha)-B_T^{(0)}(\alpha)\big).
 \label{eq:windowenergy}
\end{equation}
For the vacuum, the spectral representation of $B_T^{(0)}$ is the convolution with $K_T=|\widehat g_T|^2/(2\pi)$, whose full-line integral is one. Since $g$ is real and normalized, $\int_0^\infty |\widehat g_T(\alpha)|^2d\alpha/\pi=1$. No additional factor of two is present in (\ref{eq:main}).

Apply (\ref{eq:traceineq}) for each $\alpha$, integrate, subtract the Minkowski-vacuum ordering, and use Lemma~\ref{lem:window}. At almost every $\alpha>0$, $C_T(\alpha)\to C(\alpha)$; Fatou's lemma gives
\begin{equation}
 \liminf_{T\to\infty}\int_0^\infty\tr(C_T(\alpha))_-d\alpha
 \ge\int_0^\infty\tr C_-(\alpha)d\alpha.
\end{equation}
The vacuum ordering converges to $\int_0^\infty\tr G_-(\lambda)d\lambda$: the desired contribution follows by dominated convergence from Lemma~\ref{lem:wrongway}, and the reflected positive-frequency leakage vanishes by Lemma~\ref{lem:window}. Consequently, uniformly for states that may depend on $T$,
\begin{equation}
 \liminf_{T\to\infty}E_T\ge\int_0^\infty\left[\tr C_-(\lambda)-\tr G_-(\lambda)\right]d\lambda=I_{\rm circ}.
 \label{eq:lower}
\end{equation}

\section{Finite-band global Hadamard realization}
Fix a compact cutoff $I\Subset(0,\infty)$, a finite set of angular momenta, and compact measurable $k$-sets strictly inside the admissible branch regions, separated from $p_\pm=0$ and $E_\pm=0$. At each $\lambda\in I$, the branch fibers are complex Hilbert spaces
\begin{equation}
 \cH_{\lambda,\pm}=\bigoplus_{m\in M}L^2(K_{m,\pm}(\lambda),dk/(8\pi^2\Gamma)),\qquad
 \cH_I=\int_I^\oplus(\cH_{\lambda,+}\oplus\cH_{\lambda,-})d\lambda.
\end{equation}
The underlying real symplectic form is $\sigma(z,w)=2\operatorname{Im}\langle z,w\rangle$. For each $A=0,\ldots,3$, let $f_{A,\pm}(\lambda)$ be the Riesz vectors of the branch derivative functionals, with the negative branch coefficient conjugated as in (\ref{eq:grams}). Put
\begin{equation}
 \cK_{\lambda,\pm}=\operatorname{span}_{\mathbb C}\{f_{A,\pm}(\lambda):0\le A\le3\},\qquad
 \cK_\lambda=\cK_{\lambda,+}\oplus\cK_{\lambda,-}.
\end{equation}
Each branch has complex dimension at most four, so $d_\lambda=\dim_\mathbb C\cK_\lambda\le8$ and the real quadrature dimension is at most sixteen. The complex-linear subspace is nondegenerate for $\sigma$; its complex orthogonal complement is symplectically orthogonal and invisible to the four derivative channels.

The finite-rank support projections are measurable without choosing eigenvectors:
\begin{equation}
 B_\pm(\lambda)=\sum_{A=0}^3|f_{A,\pm}(\lambda)\rangle\langle f_{A,\pm}(\lambda)|,\qquad
 P_\pm(\lambda)=\mathrm{s}\!\lim_{n\to\infty}B_\pm(B_\pm+n^{-1}I)^{-1}.
\end{equation}
On each Borel rank stratum, a first nonzero Gram minor in a fixed channel ordering gives a measurable frame by Gram--Schmidt. At rank zero the frame is empty. The two branch projections are constructed separately, so no rank-change assumption is hidden.

Choose a measurable orthonormal canonical frame $b_1,\ldots,b_d$ of $\cK_\lambda$ and quadratures
\begin{equation}
 q_j=(b_j+b_j^\dagger)/\sqrt2,\quad p_j=(b_j-b_j^\dagger)/(i\sqrt2),\quad
 X=(q_1,\ldots,q_d,p_1,\ldots,p_d)^T,
\end{equation}
so $[X_a,X_b]=i\J_{ab}$ and $N_\lambda=\sum_jb_j^\dagger b_j=(X^TX-d)/2$. The quadratic observable $Q_\lambda=\sum_AF_A^\dagger F_A$ has the exact Weyl-ordered form
\begin{equation}
 Q_\lambda=\frac12X^TK(\lambda)X+c(\lambda),\qquad K(\lambda)\ge0.
\end{equation}
The scalar $c$ is retained. Since the vacuum covariance is $I/2$, $\tr G_-=\langle0|Q_\lambda|0\rangle=\tr K/4+c$.

Let $\epsilon>0$ have the same physical dimension as $K$ (mass cubed); if a dimensionless regulator is preferred, write $\epsilon=\epsilon_0\mu^3$ for fixed $\mu>0$. Set $K_\epsilon=K+\epsilon I_{2d}>0$. The exact finite-dimensional ground covariance is
\begin{equation}
 V_\epsilon=\frac12K_\epsilon^{-1/2}
 \left|iK_\epsilon^{1/2}\J K_\epsilon^{1/2}\right|K_\epsilon^{-1/2}.
 \label{eq:cov}
\end{equation}
The change $Y=K_\epsilon^{1/2}X$ need not be symplectic. The commutator of $Y$ is $iK_\epsilon^{1/2}\J K_\epsilon^{1/2}$. An orthogonal transformation reduces its real skew factor to two-dimensional blocks of strengths $s_j>0$ while preserving the Euclidean quadratic form. Dividing each pair by $\sqrt{s_j}$ gives canonical oscillators with vacuum variance $1/2$. Transforming back gives the stated formula. It is positive, satisfies $V_\epsilon+i\J/2\ge0$, and has all symplectic eigenvalues $1/2$. The regulated Hamiltonian is
\begin{equation}
 Q_{\lambda,\epsilon}=\frac12X^TK_\epsilon X+c-\frac{\epsilon d}{2},
\end{equation}
where the last term is required by $N=(X^TX-d)/2$. Its ground value is
\begin{equation}
 \inf Q_{\lambda,\epsilon}=\frac14\tr\left|iK_\epsilon^{1/2}\J K_\epsilon^{1/2}\right|+c-\frac{\epsilon d}{2}.
\end{equation}

On a fixed compact cutoff, $K(\lambda)$ is uniformly bounded, say $0\le K\le MI$. Thus $\epsilon I\le K_\epsilon\le(M+\epsilon)I$, and (\ref{eq:cov}) gives the uniform bound $\|V_\epsilon\|\le(M+\epsilon)/(2\epsilon)$, independent of $\lambda$ and rank stratum. The measurable covariance field, extended by the Minkowski vacuum covariance on $\cK_\lambda^\perp$, is therefore a bounded measurable covariance on the complete global one-particle direct integral. It satisfies the CCR uncertainty inequality fiberwise and globally.

The helical group acts on the two branch fibers with opposite characters. The four-channel combination $F_A$ transforms by a common character, so $Q_\lambda=\sum_AF_A^\dagger F_A$ is invariant. The number operator is invariant because it is the canonical occupation number on the branch-preserved subspace. Hence $K_\epsilon$ is invariant under the induced orthogonal symplectic action. Formula (\ref{eq:cov}) is equivariant under this action; equivalently, uniqueness of the positive-Hessian Gaussian ground state implies that the transformed covariance is the same covariance. No global positive helical Hamiltonian is used.

The bounded measurable covariance defines a quasifree state on the complete Minkowski Weyl algebra: for real test functions $f,h$, use their global Minkowski one-particle vectors $k_Mf,k_Mh$ and set $\omega_\epsilon(W(f))=\exp[-\mu_\epsilon(k_Mf,k_Mf)/2]$. The global uncertainty inequality gives positivity and the covariance bound gives continuity in the one-particle topology. The covariance perturbation is supported in compact $(\lambda,k)$ regions and finitely many $m$ sectors. For every compact spacetime set $C$ and multi-index $\alpha$, compact momentum support gives
\begin{equation}
 \sup_{x\in C}\int_B\left|\partial_x^\alpha u_{mpk}(x)\right|^2d\mu<\infty,
 \label{eq:l2bound}
\end{equation}
where $B$ is the selected compact mode band and the bound is uniform over its finite angular-momentum set. If $\Delta V_\epsilon(\lambda)$ is the covariance perturbation on $\cK_\lambda$, then Cauchy--Schwarz and $\sup_\lambda\|\Delta V_\epsilon(\lambda)\|<\infty$ bound every mixed differentiated kernel integrand by the product of the two $L^2$ norms in (\ref{eq:l2bound}). The $\lambda$ interval is compact, so for every pair of multi-indices $\alpha,\beta$,
\begin{equation}
 \sup_{(x,x')\in C\times C}\left|\partial_x^\alpha\partial_{x'}^\beta
 (W_\epsilon-W_0)(x,x')\right|<\infty.
\end{equation}
Differentiation under the mode integral is therefore justified to all orders. Hence $W_\epsilon-W_0$ is a smooth global bisolution and $\omega_\epsilon$ is Hadamard. The construction is a state on the full Weyl algebra, not a state on a cylinder or on the orbit. No Fock implementability or finite total Minkowski energy is required.

\section{Regulator removal and full-spectrum exhaustion}
Diagonalize $C(\lambda)$ by a unitary channel rotation. If $c_j$ are its eigenvalues, the corresponding commuting linear observables satisfy $[\widetilde F_i,\widetilde F_j^\dagger]=c_i\delta_{ij}$. For $c_j>0$, $\widetilde F_j/\sqrt{c_j}$ is an annihilator; for $c_j<0$, $\widetilde F_j^\dagger/\sqrt{-c_j}$ is an annihilator. Therefore
\begin{equation}
 \inf Q_\lambda=\sum_{c_j<0}(-c_j)=\tr C_-(\lambda).
\end{equation}
The remaining real quadratures span an isotropic subspace in the symplectic complement of the nonzero modes. Complete its basis to canonical pairs and squeeze the selected positions simultaneously. This gives finite-number trial states arbitrarily close to the infimum, so the regulator can be removed by comparison with each fixed trial state; a normalizable minimizer is not required. Finite-dimensional continuity of the matrix square root and absolute value gives $\lim_{\epsilon\downarrow0}\inf Q_{\lambda,\epsilon}=\tr C_-$. The vacuum comparison state gives $0\le\inf Q_{\lambda,\epsilon}\le\tr G_-$, so dominated convergence on a compact cutoff is available. Each positive-$\epsilon$ approximant is a global Hadamard state; the limit is used only at the level of infima, not as a limiting state.

For example, take nested cutoffs with $|m|\le n$, $\lambda\in[1/n,n]$, $|k|\le n$, and impose $p_\pm\ge1/n$ and $E_\pm\ge1/n$; their union exhausts the branch domains up to measure-zero boundaries. Let $G_{\pm,n}$ be the corresponding Gram matrices. Then $G_{\pm,n}\uparrow G_\pm$ in Loewner order. The function
\begin{equation}
 h(A,B)=\frac12(\tr A+\tr B-\tr|A-B|)=\tr B-\tr(A-B)_-
\end{equation}
is nonnegative and monotone in each positive argument: indeed
\begin{equation}
 h(A,B)=\min_{0\le P\le I}\tr[(I-P)A+PB].
\end{equation}
Also $h(A,B)\le\tr B$. By Lemma~\ref{lem:wrongway}, $\int\tr G_-<\infty$, and $\tr C_-\le\tr G_-$. Monotone convergence yields convergence of the finite-cutoff energies $-\int h(G_{+,n},G_{-,n})$ to $I_{\rm circ}$. A diagonal sequence of cutoff indices and positive regulators gives global helically invariant Hadamard states with sampled energy tending to $I_{\rm circ}$. Their energy density is constant along the orbit, so their normalized long-sampling value equals that constant for every $T$. Consequently
\begin{equation}
 \limsup_{T\to\infty}E_T\le I_{\rm circ}.
\end{equation}
Together with (\ref{eq:lower}), this proves (\ref{eq:main}).

\section{Relation to existing quantum energy inequalities}
Fewster and Thompson derived a closed scalar QEI for stationary worldlines in four-dimensional Minkowski spacetime. For their uniformly rotating orbit, Section 5.5 gives the Frenet--Serret-frame long-sampling constant
\begin{equation}
 -\frac{\omega^4\big(30+182(r\omega)^2+185(r\omega)^4\big)}{1440\pi^2},
\end{equation}
where $\omega$ is the proper angular velocity and $r\omega$ is the speed parameter in their notation. Under $\omega=\Gamma\Omega$ and $r=R$, this is the bound for the tetrad used here, up to spatial sign/permutation conventions that leave $\frac12\sum_A(e_A\Phi)^2$ unchanged. Their Section 6 explicitly leaves open whether the non-inertial stationary-worldline bounds are attained by global Hadamard states. Fewster and Ford later treated arbitrary uniformly rotating tetrads relative to the Frenet--Serret frame and cautioned that optimizing a QEI bound does not itself establish sharpness. The present result determines the infimum through a different spectral variational expression; it does not identify that infimum with the published QEI constant and makes no saturation claim.

Fewster's general worldline QEI establishes a rigorous lower bound for arbitrary smooth timelike curves and arbitrary global Hadamard states by positivity and microlocal spectral control. It supplies the general framework for the lower-bound step, but not the sharp four-channel trace-norm formula or its global near-minimizer construction. A recent analysis of rigid and Trocheris--Takeno rotating coordinates in unbounded Minkowski spacetime distinguishes coordinate mode representations, the absence of a globally selected rotating scalar ground state, and circular detector excitation. Its negative-corotating-frequency analysis is kinematically adjacent to the present branch decomposition, but it studies detector response and coordinate quantization, not the all-Hadamard-state long-sampling infimum of the tetrad energy density.

\section{Scope and conclusion}
The corresponding loxodromic problem shares the matrix method but uses an open wedge and a different vacuum. Here smoothness across the light cylinder is essential. The result is confined to the specified four-dimensional Minkowski model, the massless minimally coupled real scalar, the fixed subluminal circular orbit, the stated positive-orientation tetrad, and the Minkowski-vacuum reference. It concerns the long-sampling infimum over all global Hadamard states. It does not claim a finite-$T$ identity, an attained global minimizer, finite total Minkowski energy, Minkowski-Fock implementability, a global rotating ground state, saturation of the known scalar QEI constant, or extension to other trajectories or fields.

\section*{Declarations}
\noindent Funding. No external funding was received.\\
Conflicts of interest. The author declares no conflicts of interest.\\
Data availability. All arguments are analytical. No datasets were generated.\\
AI assistance. The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\end{document}